\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{microtype,booktabs,enumitem,fancyhdr,needspace,xcolor}
\definecolor{ink}{RGB}{21,65,81}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The second term in bounded-round search for two excellent elements},
pdfauthor={Wei Wang},pdfsubject={Combinatorial search and extremal set theory},
bookmarksnumbered=true]{hyperref}
\setlist[enumerate]{leftmargin=2em,itemsep=3pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.5em,itemsep=2pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\HH}{\mathcal H}

\newcommand{\one}{\mathbf 1}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\lgth}{\log_3}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\symd}{\mathbin{\triangle}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The second term in bounded-round search\\[3pt]
for two excellent elements\par}
\vspace{10pt}
{\large Wei Wang\par}
\vspace{3pt}
{\small Zhejiang University \enspace\textperiodcentered\enspace
\href{mailto:frozen2863@zju.edu.cn}{\nolinkurl{frozen2863@zju.edu.cn}}\par}
\vspace{4pt}
{\small 3 January 2027\par}
\end{center}
\begin{abstract}
An arbitrary subset of an \(n\)-element set is marked. A query asks
whether a specified set contains a mark. A deterministic strategy
submits all queries in a round before seeing any of their answers.
It must find two distinct marked elements or report that fewer exist.
With at most \(r\) rounds, write \(M_r(n)\) and \(K_r(n)\) for the
minimum worst-case total number of queries and the minimum worst-case
size of the largest batch, respectively. For fixed \(r\ge2\), as \(n\to\infty\),
\[
\begin{aligned}
 M_r(n)&=r(rn)^{1/r}+(r-2)\log_3\big((rn)^{1/r}\big)+O_r(1),\\
 K_r(n)&=(rn)^{1/r}+\frac{r-2}{r}\log_3\big((rn)^{1/r}\big)+O_r(1).
\end{aligned}
\]
A single construction attains both bounds. It uses pairs
of queries to encode ternary digits. We show why ternary splits are
also necessary. For \(r\ge3\) and fixed
additive slack in the total budget, the first queries contain pairwise disjoint
subsets covering all but \(O(n^{1-1/r})\) points. On some feasible
first-round history, a path of restrictions of the second batch exhibits
\(\log_3\big((rn)^{1/r}\big)+O(1)\) pairs with bounded total deviation
from equal thirds. We also give a tail bound for the deviations when a
uniformly chosen point determines the path.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let \(E\) be an unknown subset of \([n]=\{1,\ldots,n\}\). Following
Katona~\cite{kat}, call its elements \emph{excellent}, or marked.
A query \(Q\subseteq[n]\) returns \(\one_{\{E\cap Q\ne\varnothing\}}\).
A positive set contains a mark. The sets queried together can overlap
arbitrarily. A deterministic strategy chooses a whole batch using only
answers from previous rounds. It must exhibit two distinct members of
\(E\) when \(|E|\ge2\) and report insufficiency otherwise. Both the
empty set and the entire ground set are allowed as inputs.

Let \(k_i(E)\) be the batch sizes, with zeros appended for unused rounds.
Write
\[
 M_r(n)=\min_{\mathcal A}\max_E\sum_{i=1}^r k_i(E),\qquad
 K_r(n)=\min_{\mathcal A}\max_{E,i} k_i(E).
\]
Both minima range over correct strategies with at most \(r\) rounds.
They can be optimized separately. In particular \(M_r(n)\le rK_r(n)\).
Computation between batches is free.

\subsection{The logarithmic correction}

Katona~\cite[Theorem~3.9]{kat} determined the two-round complexity
for finding one excellent element. Gerbner and Vizer~\cite{gv}
considered a request for \(d\) excellent elements when the number of
marks is unknown. In their notation \(M_r(n)=P(n,?,2,r)\).
For \(d=2\), Theorem~2 of their 2016 preprint gives lower and upper
bounds with leading terms \(r(2n)^{1/r}\) and \(r(2^{r-1}n)^{1/r}\),
respectively. Wang~\cite[Theorem~1]{first} determined the leading term
for general fixed \(d\).

\Needspace{6\baselineskip}
For a request for two marks and fixed \(r\ge2\), call \(p=(rn)^{1/r}\)
the \emph{baseline batch size}. It is the leading term of both
\(M_r(n)/r\) and \(K_r(n)\). It is a real number, whereas actual
batch sizes are integers. The bounds in~\cite{first} leave
\(-O_r(1)\le M_r(n)-rp\le O_r(\log n)\). The two-round capacity
for this case is given in~\cite[Theorem~2]{first}.

\begin{theorem}\label{th:main}
For each fixed integer \(r\ge2\), as \(n\to\infty\),
\begin{equation}\label{eq:main}
\begin{aligned}
 M_r(n)&=r(rn)^{1/r}+(r-2)\lgth\big((rn)^{1/r}\big)+O_r(1),\\
 K_r(n)&=(rn)^{1/r}+\frac{r-2}{r}\lgth\big((rn)^{1/r}\big)+O_r(1).
\end{aligned}
\end{equation}
A single family of strategies attains both upper bounds.
\end{theorem}

In particular, \(0\le rK_r(n)-M_r(n)=O_r(1)\). Every strategy
minimizing the peak therefore comes within a bounded number of queries
of the optimal total. When only one mark is requested, the product criterion
in~\cite[Corollary~3.3]{first} already gives a bounded error in the
leading term. For two marks the first unbounded correction occurs in
three rounds,
\[
             M_3(n)=3(3n)^{1/3}+\tfrac13\lgth(3n)+O(1).
\]
Why does a logarithm to base three enter a problem with binary answers?
Two queries with no common point in a candidate set divide its points
into at most three classes, with incidence patterns \(00,01,10\).
Give the two queries the same group of outside points. A negative
answer clears that group. Two positive answers guarantee either a
mark in the group or two marks inside the candidate set. This is enough
to save a separate test of the group. In the idealized calculation,
\(\lgth p\) equal ternary splits reduce the candidate set by a factor
of \(p\). The lower bound shows that even
arbitrarily overlapping queries cannot improve the resulting coefficient.

Here the number requested need not bound the number present. Two
positive answers may come from a single mark, and after finding one
mark we may still face arbitrarily many others. Bshouty and
Haddad-Zaknoon~\cite{bh} study related partial detection problems.
Bshouty~\cite[Theorems~1 and~2]{partial} gives bounds for randomized
non-adaptive tests with success probability at least \(2/3\) on each
input containing at least the requested number of marks. Here we
require correctness on every input, including those with too few marks,
and allow adaptation between rounds.

\subsection{Stability}

For \(r\ge3\) we allow an additive slack \(0\le u\le C_0\ln p\)
in the following budget, where \(C_0>0\) is fixed.
\begin{equation}\label{eq:near}
                      S\le rp+(r-2)\lgth p+u .
\end{equation}
Here \(S\) bounds the cost of every input. All constants in stability
statements may depend on \(r,C_0\). Write \(D=1+u\).

\Needspace{11\baselineskip}
\begin{theorem}\label{th:first}
For fixed \(r\ge3\) and \(C_0>0\), let a correct strategy satisfy
\eqref{eq:near} and let \(Q_1,\ldots,Q_q\) be
its first batch. Then \(q=p+O(\sqrt{pD})\). Put \(w=n/q\). For every
\(J\subseteq[q]\),
\[
              \left|\bigcup_{i\in J}Q_i\right|\ge |J|w-O(Dw).
\]
There are pairwise disjoint \(D_i\subseteq Q_i\) such that
\[
       |D_i|\le\floor w,\qquad \sum_{i=1}^q(w-|D_i|)=O(Dw).
\]
\end{theorem}

For bounded slack, the uncovered fraction is \(O(1/p)\).
The restriction to subsets is essential. One extra query of the whole
ground set can add \(n\) incidences without affecting the rest of the
strategy. An ignored empty query shows that the order of the total
deficit cannot be reduced in general.

Our other stability result locates ternary splits in an arbitrary
second batch on a suitable history. Informally, a short positive set
is repeatedly restricted to a class on which some of the answers
are fixed. At a two-query split, the three possible incidence
patterns on this set are \(00,01,10\). With bounded slack, some path has bounded total
deviation of the frequencies from one third. The two queries at
most such splits nearly coincide on the remaining outside points. Theorem~\ref{th:tree}
gives the precise quantifiers, including the distribution of paths.
Neither result assumes that queries were designed as a partition.

\subsection{Outline}

We first give the construction. Its main feature is that auxiliary
queries also test groups that would otherwise require separate queries.
Section~\ref{sec:state} recalls the state description and basic capacity
bounds, in the spirit of~\cite{gv,first}.
Section~\ref{sec:three} gives a short, independent proof of the first
nonzero correction. Sections~\ref{sec:cover} and~\ref{sec:loss} prove
the general state estimate by induction. Section~\ref{sec:root}
applies it at the root and proves Theorem~\ref{th:first}.
Section~\ref{sec:shape} extracts the ternary structure.

\section{A construction with an optional second block}\label{sec:upper}

Choose a reference size \(P\) sufficiently large in terms of \(r\).
We will take \(P=p\) when applying the construction. With \(t\) rounds
remaining, let \(b_t\) be the base budget for that batch, an integer
between \(P/2\) and \(2P\). Write \(V_t\) for the product of the
remaining base budgets and \(s\) for the length of the ternary words,
\[
 V_t=\prod_{j=1}^t b_j,\qquad s=\ceil{\lgth P}.
\]

\begin{proposition}\label{prop:upper}
If \(V_r\ge rn\), there is a correct strategy whose batch with \(t\)
rounds left has size at most
\[
            b_t+s\,\one_{\{2\le t\le r-1\}}+O_r(1)
\]
on every input. It can return the whole marked set when it has fewer
than two elements.
\end{proposition}

\subsection{The invariant}

At the start, query a partition into sets of size at most
\(\floor{V_{r-1}/r}\), using as few sets as possible. The number of
queries is at most \(b_r+O_r(1)\), since \(b_r/V_{r-1}=O_r(1)\).
If all answers are negative we are done. Keep the first positive block
\(A\) and, if present, the second positive block \(B\). Take \(B\)
empty if necessary.

At each subsequent stage the blocks are disjoint. The set \(A\) is
positive and \(B\) may be empty or have no marks. The retained union
contains at least \(\min(2,|E|)\) marks. With \(t\) rounds left we maintain
\begin{equation}\label{eq:inv}
            |A|\le V_t/(t+1),\qquad t|A|+|B|\le V_t .
\end{equation}
This holds immediately after the first round. When \(t=1\), test
the retained elements individually. For \(t\ge2\) put
\[
     L=V_{t-1},\qquad w=\floor{L/t},\qquad d_0=\ceil{w/3^s}.
\]
Partition \(A\) into rows of length at most \(w\), filling rows in
order. Query each row. Subdivide each row into at most \(3^s\) cells
of size at most \(d_0\) and assign distinct length-\(s\) words over
\(\{0,+,-\}\) to its cells. The same words can be used in different rows.
The weight of a word is its number of nonzero coordinates.

\subsection{The simultaneous queries}

Pad \(B\) by known unmarked elements to size \(V_t-t|A|\).
In the group count below, \(|B|\) denotes this padded size, which is
at least \(V_t/(t+1)\). Omit dummy elements from actual queries. Define
\[
 \begin{split}
 u_i&=\min\{w,d_0\,2^{i-1}3^{s-i+1}\}\quad(1\le i\le s),\\
 v&=\min\{w,d_0\,2^s\},\qquad
 N(a)=L-(t-1)a\quad(0\le a\le w).
 \end{split}
\]
In particular \(N(a)\ge L/t\). Use disjoint groups of this padded \(B\).
The following tests are submitted together with all row tests.
\begin{enumerate}
\item For each coordinate \(i\), allocate a group \(G_i\) of size
\(N(u_i)\). Ask two questions, adjoining \(G_i\) to the cells with
symbol \(+\) in coordinate \(i\), and to those with symbol \(-\),
respectively, across all rows.
\item For each \(0\le f<s\), allocate a group \(H_f\) of size \(N(v)\).
Ask one question on its union with all cells of weight \(f\).
\item Partition the remaining elements of \(B\) into ordinary groups
of size \(N(d_0)\), with a possibly shorter last group. Query each.
\end{enumerate}
There is room for all the designated groups, since \(2sL=o(V_t)\).
No choice here depends on the number of positive rows.

\subsection{Reading the answers}

If two or more rows are positive, keep any two as the new blocks.
They satisfy~\eqref{eq:inv} for \(t-1\) since \(tw\le L\).
Suppose only one row is positive. All marks of \(A\) are in that row.

\paragraph{A pair of positive answers.}
Take the first coordinate \(i\) for which both tests are positive.
Discard only the cells carrying a sign with a negative test in a
preceding coordinate. This excludes at least one sign per such coordinate.
The remaining candidate set \(A'\) in the row has size at most \(u_i\).
Keep \(A'\) and \(G_i\). If \(G_i\) has no mark, the two signs must
both occur among the marked cells. Thus the new union has at least
two marks in either case.

\paragraph{No such pair.}
All the \(G_i\) are empty of marks. Read the answers \(00,10,01\)
as \(0,+,-\), respectively. Let \(z\) be the weight of the resulting
word \(a\). Every marked cell has a word obtained from \(a\) by
changing some signs to zero. There are at most \(2^z\) such words,
so their cells give a positive candidate set of size at most \(v\).

If some weight test with \(f<z\) is positive, keep this candidate set
and \(H_f\). If \(H_f\) has no mark then a marked cell of weight \(f\)
could not by itself have produced \(a\). Again there are at least two
marks in the retained union.

Otherwise every marked cell has weight \(z\), hence word \(a\), and
all marks of \(A\) lie in that one cell. Keep it. Any positive ordinary
test or positive weight test of weight different from \(z\) supplies
a positive group, which we keep as the second block. If there is no
such test, keep \(H_z\) when \(z<s\), and the empty set when \(z=s\).
This retains every possible mark of \(B\) in the last case. In particular
the rule never needs to decide whether a positive test of weight \(z\)
was caused by a mark of \(B\).

In each branch the new first block has size at most \(w\le L/t\).
Whenever its size is bounded by \(a'\in\{u_i,v,d_0\}\), the associated
group has size at most \(N(a')\) in the corresponding case. For the
single cell we use \(N(v)\le N(d_0)\) for any weight group.
Consequently~\eqref{eq:inv} is preserved. If the original input has
fewer than two marks, the retained union contains all of them.

\begin{example}\label{ex:nine}
With nine single-point cells and two coordinates, \(+-\) can result
from a mark in cell \(+-\) or from marks in \(+0\) and \(0-\).
In the latter case the weight-one test is positive. If that test is
positive in the former case as well and there is only one mark in
the row, \(H_1\) must contain a mark. Both possibilities call for the
same next batch. If the tests of weights zero and one are negative,
the marked cell is \(+-\).
\end{example}

\subsection{Accounting for the batch sizes}

We have \(d_0=O_r(L/P)\), since \(3^s\ge P\) and \(L\gtrsim_r P\).
Moreover \(d_0\,3^s=O_r(L)\), whence
\[
 \sum_{i=1}^s u_i=O_r(L)\sum_{i=0}^{s-1}(2/3)^i=O_r(L),
 \qquad sv=O_r(Ls(2/3)^s)=o_r(L).
\]
Thus the \(2s\) designated groups contain \(2sL-O_r(L)\) elements.
Since \(N(d_0)=L(1-O_r(1/P))\) and \(|B|=O_r(PL)\) after padding,
at most \(|B|/L-2s+O_r(1)\) ordinary groups are needed.
The number of rows is at most \(t|A|/L+O_r(1)\), including the error
from rounding \(w\). Adding the \(3s\) mixed queries gives
\[
                 \frac{t|A|+|B|}{L}+s+O_r(1)=b_t+s+O_r(1).
\]
This proves Proposition~\ref{prop:upper}.

\begin{proof}[Proof of the upper bounds in Theorem~\ref{th:main}]
Take \(P=p\), let \(s=\ceil{\lgth p}\) and set
\[
 Q=\ceil{p+(r-2)s/r}+1,\qquad
 b_1=b_r=Q,\qquad b_t=Q-s\quad(1<t<r).
\]
All factors are \(p+O_r(\ln p)\) and their deviations from \(p\)
sum to at least \(r\). Expanding their product gives
\[
             V_r\ge p^r+rp^{r-1}-O_r(p^{r-2}\ln^2p)\ge rn
\]
for large \(p\). The proposition gives at most \(Q+O_r(1)\)
queries in every batch.
\end{proof}

\section{Residual families and capacity}\label{sec:state}

\subsection{Restrictions of a strategy}

Remove the union of all negative queries. On the remaining set \(U\),
intersect every positive query with \(U\), obtaining an indexed family
\(\HH\) of nonempty sets. Every subset of \(U\) meeting all members of
\(\HH\) is possible. The family may be empty. Writing \(\HH=(F_i)_{i\in I}\), put
\[
 a=\min\big(\{|U|\}\cup\{|F|:F\in\HH\}\big),\qquad
 b=\min\big(\{|U|\}\cup\{|F_i\cup F_j|:i,j\in I,\ i\ne j\}\big).
\]
Distinct indices may give identical sets. We may discard
redundant requirements or impose extra requirements when restricting
the inputs. We always specify the family used to compute these minima.
Write \(\tau(\HH)\) for the least size of a set meeting every member.

We will often work within an already specified batch. After restricting
the inputs, some answers become constant. One may simulate these
answers, retaining the original queries at all other indices. Subsequent
rounds can depend on the full simulated transcript. In particular,
fixing one marked point \(x\) and specifying that some other points
are unmarked reduces the request to finding one mark on the rest.
If two are returned, one differs from \(x\), and insufficiency means
there are no other marks. Requirements and queries containing \(x\)
are satisfied. Tests on the remaining ground set are their traces
there.

In several arguments we first consider the answers when every currently
available point is marked, to deduce the existence of certain indices.
We then restrict the inputs anew, possibly making some of these answers
negative. No strategy has been allowed to replace its unprocessed
queries in the current batch.

\begin{lemma}[Last batch]\label{lem:last}
Suppose \(m\) queries suffice in one batch to find \(d\) marks, or
report insufficiency, subject to \(\HH\). There is \(D\subseteq U\)
with \(|D|\le m\) such that, for \(Z=U\setminus D\),
\[
 |Z|\ge d\quad\Longrightarrow\quad
 \tau\big(\{F\in\HH:|F\cap Z|\le1\}\big)\ge d.
\]
In particular \(a\le m+1\) for \(d=1\), and \(b\le m+2\) for \(d=2\).
\end{lemma}
\begin{proof}
Starting with \(D=\varnothing\), whenever a query has just one point
outside \(D\), add that point. Each query contributes at most once.
Suppose the conclusion fails with a transversal \(T\) of size less
than \(d\). The input \(Z\cup(T\cap D)\) meets every requirement.
Removing any one point in \(Z\setminus T\) preserves this property
and all answers, since no query meets \(Z\) just once. Thus only
points of \(T\) can be returned with certainty, a contradiction.
For \(d=2\) either \(|U|\le m+1\) or at least two indices in the
displayed family give a union of size at most \(m+2\). The case
\(d=1\) follows in the same way.
\end{proof}

\subsection{Two bounds before the logarithmic correction}

Here and below \(S\) is an upper bound on the remaining total budget.
These elementary estimates are special cases or variants of the
capacity argument in~\cite{first}. We include proofs to track the
effect of fixing part of a batch.

\begin{lemma}\label{lem:cap}
With \(t\ge1\) rounds left, a solvable request for one mark satisfies
\(a\le(S/t+1)^t\). A solvable request for two satisfies
\[
 \Phi_t:=(t-1)a+b\le(S/t+2)^t.
\]
For two marks, if \(t\ge2\) and the current batch has size \(k\), then
\begin{equation}\label{eq:cap}
 \Phi_t\le(k+2)\left(\frac{S-k}{t-1}+2\right)^{t-1}.
\end{equation}
\end{lemma}

\begin{proof}
The base cases follow from Lemma~\ref{lem:last}. For one mark, suppose
all solvable states after the batch have minimum at most \(L\). Then
\(j\) queries before that stage imply \(a\le(j+1)L\). Indeed, if
\(a>(j+1)L\), repeatedly answer negatively any query whose current
trace has size at most \(L\) and remove that trace. All old sets and
the universe still have size greater than \(L\). Answer all remaining
queries positively, a contradiction. Induction on \(t\) followed by
the arithmetic--geometric mean inequality proves the bound for one mark.

For two marks use induction on \(t\), and within a batch on \(k\) with
the future budget \(S-k\) fixed. Write \(L_0\) for the power on the
right of~\eqref{eq:cap}. For \(k=0\) use
\(\Phi_t\le2\Phi_{t-1}\), since \(a\le b\). Suppose
\(\Phi_t>(k+2)L_0\). Choose \(L>L_0\) with \(\Phi_t>(k+2)L\)
and set \(y=L/t\). In particular
\(|U|>(k+2)y\). Among the old sets and the nonempty current queries
there must be \(j\in\{1,2\}\) indices whose union \(V\) has size
less than \(jy\). Otherwise marking the whole universe gives
\(a'\ge y,\ b'\ge2y\), hence \(\Phi_{t-1}'\ge L>L_0\).

Let \(c\) of the selected indices be current queries. The set \(V\)
cannot contain two complete old sets, since then
\(\Phi_t\le t|V|<jL\). If it contains none, remove \(V\), answering
the \(c=j\) queries negatively. The potential falls by at most
\(t|V|<cL\), contrary to the induction on \(k\).
Otherwise fix just one mark in \(V\), in its unique complete old set.
The \(c\ge j-1\) current answers are fixed. The residual minimum for
one mark is at least
\[
 b-|V|\ge\Phi_t-t|V|>(k+2-j)L\ge(k-c+1)L.
\]
This contradicts the one-mark bound with \(k-c\) queries before the
future stage. This proves~\eqref{eq:cap}, and the arithmetic--geometric
mean inequality finishes the induction.
\end{proof}

\begin{lemma}[A first history]\label{lem:history}
For an unrestricted universe of size \(N\) and \(q\) given queries,
there is a feasible history with \(a\ge y,\ b\ge2y\), where
\(y=N/(q+2)\).
\end{lemma}
\begin{proof}
While possible, select \(j=1\) or \(2\) unprocessed queries whose
remaining union has size less than \(jy\). Answer them negatively
and remove the union. At least \(2y\) points remain. Marking all of
them gives the required history.
\end{proof}

We record a quantitative form of the arithmetic--geometric mean
inequality. For a fixed number \(d\) of nonnegative factors of mean
\(m>0\), a product at least \((1-\xi)m^d\), with \(0\le\xi\le1/2\),
forces every factor to be \(m+O_d(m\sqrt{\xi})\). Indeed all factors
are at least \(m/(2d^{d-1})\). Replacing any two by their average
increases the product by their squared difference divided by four,
times the product of the others.

\section{Why base three appears}\label{sec:three}

We first prove the lower bound for three rounds directly. This
special case illustrates the source of the correction without the
induction needed to propagate it to earlier rounds.

\begin{proposition}\label{prop:two}
Suppose the current batch has \(k\) questions and the final one has
at most \(m\). Write
\[
 L=m+2,\qquad \Delta=k+5-(a+b)/L,\qquad D_*=\frac{L\Delta}{L-1}.
\]
If \(a>2L\), then \(\Delta\ge0\) and
\begin{equation}\label{eq:direct}
                b/L-k/2-3\le2D_*+3^{D_*}.
\end{equation}
\end{proposition}

\begin{proof}
As long as every old set and the universe have size greater than
\(2L\), consider marking all remaining points. By Lemma~\ref{lem:last}
there are two unprocessed nonempty queries with union of size at most
\(L\), since no old set can participate. Answer these queries negatively
and remove their union. This must eventually leave a set \(A_0\), an
old set or the universe, of size in \((L,2L]\). Impose the requirement
that \(A_0\) be hit. If \(c\) queries have been used, at most \(cL/2\)
points have been removed and \(cL/2\ge a-2L\). On the complement
\(B_0\) of \(A_0\) in the remaining universe, each other old set and
\(B_0\) itself have size at least \(F=b-cL/2-2L\), by the definition
of \(b\). If the universe triggered the stop then \(F\le0\).

Take any \(\ell\) more queries with union of size \(z\) on \(B_0\).
Then
\[
           F-z\le(k-c-\ell+1)L,\qquad W:=\ell L-z\le\Delta L.
\]
Indeed if \(F-z>0\), fix a unique mark in \(A_0\) and delete the
union on \(B_0\). The first inequality follows by the one-mark bound
before a last batch. It is automatic for \(F-z\le0\). The second
follows by rearranging. Taking \(\ell=0\) gives \(\Delta\ge0\).

Now choose these queries successively. Keep a nonempty \(A\subseteq A_0\)
required to be hit, initially \(A_0\), and remove from \(B_0\) the
part covered by the chosen queries. While \(F-z>L\), mark all current
points provisionally. In Lemma~\ref{lem:last}, the family with
transversal number at least two can only use \(A\) and unprocessed
queries. Indeed the other old sets are too large, and past answers
are already implied on this restriction. Let \(j\ge1\) be the number
of new indices in that family.
\begin{itemize}
\item If \(j=1\), the query must be disjoint from \(A\), and the two
sets have union of size at most \(L\). Remove the trace of the query.
The increase in \(W\) is at least \(|A|\).
\item If \(j\ge2\), no point of \(A\) lies in all \(j\) queries.
There are at most \(2^j-1\le3^{j-1}\) incidence patterns on \(A\).
Restrict \(A\) to a largest class and remove all points of the
\(j\) queries from the remaining outside set. The union removed has
size at most \(m+j\), so \(W\) increases by at least \((j-1)(L-1)\).
\end{itemize}
In each step the selected answers are fixed under the new restriction.
The process stops since it uses fresh indices. A final deletion that
would make a requirement empty causes no difficulty, as the inequality
for \(W\) applies to every choice of indices.

Write \(v=\sum_{j\ge2}(j-1)\), summed over the latter steps. They use
at most \(2v\) queries and \(v\le D_*\). The other steps each cost
more than \(L3^{-v}\) in \(W\), so there are at most
\((D_*-v)3^v\le3^{D_*}\) of them. At the stop,
\(b-cL/2-3L\le z\le\ell L\). This proves~\eqref{eq:direct}.
\end{proof}

For three rounds consider a total budget \(S\le3p+3\lgth p\).
Take the history of Lemma~\ref{lem:history} after the first \(q\)
queries. Let the second batch have size \(k\) and \(m=S-q-k\).
By Lemma~\ref{lem:cap},
\[
             p^3\le(q+2)(a+b)\le(q+2)(k+2)(m+2).
\]
Thus \(q,k,m\sim p\), and \(a>2L,\ b/(kL)\ge2/3-o(1)\) for
\(L=m+2\). Proposition~\ref{prop:two} gives
\(D_*\ge\lgth p-O(1)\) and therefore \(\Delta\ge\lgth p-O(1)\).
It follows that
\[
             p^3\le(q+2)(k+5-\lgth p+O(1))(m+2).
\]
Taking the arithmetic mean gives \(S\ge3p+\lgth p-O(1)\).

The first kind of step is expensive until the set \(A\) becomes
small. The second kind divides this set into at most three classes
per unit of loss, with equality possible for a pair of queries.
For more rounds we need a version of the first cost that still
detects a logarithmic loss in the next batch.

\section{A bound in the presence of a small positive set}\label{sec:cover}

For a state with \(t\ge1\) rounds remaining and total budget \(S\),
let \(P\) be the mean remaining budget plus a fixed allowance of
three queries. Its powers \(X,H\) give the scales of the capacity
and its change under a unit increase in \(P\), respectively. Put
\[
      P=S/t+3,\qquad X=P^t,\qquad H=P^{t-1}.
\]
When \(t\ge2\) and the batch size is \(k\), put
\[
 R=(S-k)/(t-1)+3,\qquad L=R^{t-1},\qquad h=R^{t-2}.
\]
Thus \((k+3)L\le X\), \(k,R=O_t(P)\), \(L,kh=O_t(H)\).
Throughout these sections \(t\) is fixed. Write
\(\omega=\sqrt{(\ln P)/P}\). By the quantitative mean inequality,
\begin{equation}\label{eq:scale}
 kL\ge X-O(H\ln P)
 \quad\Longrightarrow\quad
 k,R=P(1+O(\omega)),\qquad L/H=1+O(\omega).
\end{equation}
In particular the relative errors multiplied by \(\ln P\) tend to
zero. We use \(f\asymp g\) for positive quantities whose ratio is
bounded above and away from zero.

\begin{lemma}\label{lem:common}
Suppose the request for two marks is solvable and \(|U|>X\).
There is a subfamily of old sets of transversal number at least two,
each of size at most \(X\), such that every \(j\ge1\) of its members
have union of size at most \(X+C_t jH\).
\end{lemma}
\begin{proof}
For \(t=1\) apply Lemma~\ref{lem:last}. Otherwise form \(D\) by
repeatedly removing a query with at most \(L\) points outside \(D\)
and adding its points to \(D\). Initially \(D=\varnothing\), and
finally \(|D|\le kL\). Use all old sets with at most \(L\) points
outside \(D\). The size bounds follow from \((k+3)L\le X\).

If some \(x\in U\) hits all these sets, prescribe just \(x\) as
marked on \(D\cup\{x\}\). This fixes the removed answers. Require all
remaining queries to be positive. Requirements still to be met on
\(U\setminus(D\cup\{x\})\) have size greater than \(L\), since they
do not contain \(x\). The residual universe has size greater than
\(3L-1\). Hence this is a feasible request for one mark with minimum
greater than \(L\), contradicting Lemma~\ref{lem:cap}.
\end{proof}

\begin{lemma}[One distinguished requirement]\label{lem:dichotomy}
Write \(U=A\sqcup B\), require \(A\) to be hit, and denote the other
old sets by \(F_i\). Put \(a_*=|A|>0,\ B_i=F_i\cap B\).
Assume \(|B|>4X\) and that the request for two marks is solvable.
For all sufficiently large \(P\), one of the following holds, with
constants \(C_t>0\) and \(\gamma=1/16\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are \(j\ge2\) indices \(J\) such that
\[
 A\cap\bigcap_{i\in J}F_i=\varnothing,\qquad
 |B_i|\le X+C_tH\ (i\in J),\qquad
 \left|\bigcup_{i\in J} B_i\right|\le X+C_tjH .
\]
\item We have \(a_*\le X\), and some \(F_i\) disjoint from \(A\)
satisfies
\begin{equation}\label{eq:single}
        |F_i|\le X-H\lgth a_*-\gamma a_*+C_tH .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For one round use Lemma~\ref{lem:last}. If there are two or more
\(F_i\) in the resulting family, take all of them in (i).
Otherwise \(A\) and one \(F_i\) are disjoint with
\(a_*+|F_i|\le S+2\), giving (ii) since
\(\lgth a_*\le a_*/2+O(1)\).

Assume \(t\ge2\) and the lemma proved at \(t-1\). We specify constants
in order to make the use of (i) unambiguous. Bounds on individual
steps below use only Lemma~\ref{lem:common} and the induction constants.
Their total negative errors, at most a constant times \(kh\), are
bounded by \(C_0'H\) for a fixed \(C_0'\). Choose the constant for
(i) large enough to absorb \(C_0'H+5L\) and the bounds of
Lemma~\ref{lem:common}. The constant in (ii) may then be increased
separately.

Suppose (i) fails. Lemma~\ref{lem:common} gives \(a_*\le X\) and a
set disjoint from \(A\), as otherwise its subfamily would give (i).
Let \(b_*\) be the minimum size of such a disjoint set. We have
\(a_*+b_*\le X+O(H)\). It suffices to treat
\(b_*>X-H\lgth a_*-\gamma a_*\), so
\[
          a_*=O(H\ln P),\qquad b_*\ge X-O(H\ln P).
\]

\paragraph{A test for any selection of indices.}
Select \(\ell\) current queries. Let \(D\) be their full union on
\(B\), \(z=|D|\), and \(W=\ell L-z\). Suppose \(W\ge-C_0'H\).
Extend \(D\) to \(D^+\) by processing the remaining queries with at
most \(L\) points of \(B\) still outside the union, until no such query
remains. Thus \(|D^+|\le kL-W\). Put
\(J=\{i:|B_i\setminus D^+|\le L\}\).
No \(x\in A\) meets all the corresponding \(F_i\). If it did, keep
just that mark in \(A\), leave \(D^+\) unmarked and require the
unprocessed queries to be positive. All unsatisfied requirements
have more than \(L\) points left. Also \(|B\setminus D^+|>L\)
for large \(P\) by \(|B|>4X\). This again contradicts the one-mark
bound.

Two or more indices in \(J\) would give (i), since any \(j\) of them
have union on \(B\) of size at most \(kL-W+jL\). Hence \(J\) has
just one index \(i_0\), with \(F_{i_0}\) disjoint from \(A\). Thus
\begin{equation}\label{eq:full}
                         b_*\le kL+L-W .
\end{equation}
If \(|B_i\setminus D|\le4L\) for any \(i\ne i_0\), that index together
with \(i_0\) also gives (i), since the union on \(B\) has size at most
\(kL-W+5L\). Thus as soon as any such small remainder occurs we have
\(z\ge b_*-4L\). With the empty selection,
\eqref{eq:full} implies~\eqref{eq:scale}. In particular \(R\) is
large enough for induction in what follows.

\paragraph{Producing a selection.}
Keep a nonempty \(A'\subseteq A\), initially \(A\), required to be hit.
Keep \(B\setminus D\) outside it. Previously selected queries are
constant on \(A'\) and have no remaining outside points. Stop when
some \(|B_i\setminus D|\le4L\). Until then mark all current points
provisionally. In the resulting state for \(t-1\) rounds keep only
\(A'\), the other old requirements and the nonempty unprocessed
queries. We may first remove empty queries one at a time, increasing
\(W\) by \(L\) each time.

If \(|A'|>4L\), Lemma~\ref{lem:common} at \(t-1\) supplies two
unprocessed queries with union of size at most \(L+O(h)\).
Indeed all prior requirements are too large. Answer both negatively,
removing their points on both sides. This leaves \(A'\) nonempty,
and increases \(W\) by at least \(L-O(h)\).

If \(|A'|\le4L\), apply the induction hypothesis with distinguished
set \(A'\). The condition \(|B\setminus D|>4L\) follows from
\(z\le kL+C_0'H\). The individual size bounds rule out all old \(F_i\).
In case (i) select the \(j\) queries supplied, restrict \(A'\) to
a largest incidence class, and delete their full remaining union on
\(B\). This keeps at least a fraction \(3^{-(j-1)}\) of \(A'\)
and increases \(W\) by at least \((j-1)L-O(jh)\). In case (ii)
remove the one query disjoint from \(A'\) and its remaining points.
The increase in \(W\) is at least
\begin{equation}\label{eq:price}
                 h\lgth |A'|+\gamma |A'|-O(h).
\end{equation}
An empty query at this stage satisfies the same estimate since
\(\gamma|A'|\le L/4\) and \(h\lgth(4L)=o(L)\).

The bounds show inductively that \(W\ge-C_0'H\) at every prefix.
Thus~\eqref{eq:full} is always available. Notice that its proof may
use \emph{any} \(x\) in the original \(A\), which explains why we
removed the full outside union here. Each step uses new indices and
a step exists until the stopping condition holds.

\paragraph{Summing the increases.}
At termination,
\[
    -C_0'H\le W\le O(H\ln P),\quad
    z\ge b_*-4L,\quad \ell=k-O(\ln P).
\]
The last estimate follows from \(\ell L=z+W\ge X-O(H\ln P)\)
and \(kL\le X\). Let \(q_0\) count the pairs selected while
\(|A'|>4L\) and \(v\) be the sum of \(j-1\) in case (i) thereafter.
Then \(q_0+v=O(\ln P)\), and there are only \(O(\ln P)\) empty queries
in the first stage. Hence the second stage is reached, with
\(k-O(\ln P)\) single steps including its empty queries.

Let \(a_0\) be the size at entry to that stage. We claim
\begin{equation}\label{eq:entry}
             q_0+\lgth a_0\ge\lgth a_*+\gamma a_*/H-O(1).
\end{equation}
If no points of \(A\) were removed, \(a_*=a_0\le4L\). Otherwise
\(2L\le a_0\le4L\) and \(q_0\ge(a_*-4L)/(2L)\). Use \(L/H\to1\)
and the lower bound on \(x/2-\lgth x-x/8\) for \(x\ge1\), with
\(x=a_*/L\).

At each subsequent single step \(|A'|\ge a_0\,3^{-v}\). Dropping
the positive linear term in~\eqref{eq:price} gives, with \(s_0\)
the actual number of such steps,
\[
 \frac W L\ge q_0+v+\frac{s_0}{R}(\lgth a_0-v)-O(1)
              \ge q_0+\lgth a_0-O(1).
\]
Indeed \(s_0/R=1+O(\omega)\) by~\eqref{eq:scale}.
Combining~\eqref{eq:full} and~\eqref{eq:entry} now proves
\eqref{eq:single}, since replacing \(L\) by \(H\) in the loss costs
\(O(H\omega\ln P)=O(H)\).
\end{proof}

\section{The cost when both increments are large}\label{sec:loss}

\begin{proposition}\label{prop:loss}
Fix \(t\ge2\) and \(\eps>0\). If two marks can be found within the
given budget, with the usual provision for insufficiency, and
\(a,b-a\ge\eps X\), then
\begin{equation}\label{eq:loss}
              \Phi_t\le X-(t-1)H\lgth P+O_{t,\eps}(H).
\end{equation}
\end{proposition}

\begin{proof}
We use induction on \(t\), starting with \(t=2\). We may assume
\(\Phi_t\ge X-tH\lgth P\). Lemma~\ref{lem:cap} gives
\(\Phi_t\le(k+3)L\le X\), so~\eqref{eq:scale} holds.

\subsection*{Removing small unions}

Put \(g=\lgth R\) and
\[
               y=\frac{L-(t-2)hg+Ch}{t}.
\]
For \(t=2\) use \(C=1\). Otherwise choose \(C\) strictly larger than
the error constant in~\eqref{eq:loss} at \(t-1\) with
\(\eps'=1/(3t)\). While all old sets and the universe have size
greater than \(2L\), select one query with trace smaller than \(y\)
or two with union smaller than \(2y\), answer negatively, and remove
the covered points.

To see that this is possible, suppose no such selection exists.
Marking all remaining points gives \(a'\ge y,\ b'\ge2y\).
For \(t=2\) this violates \(b'\le S-k+2<L\). For \(t\ge3\),
\((t-2)a'+b'\le L\) then forces
\[
                 a'=L/t+O(hg),\qquad b'=2L/t+O(hg).
\]
Thus \(a',b'-a'\ge\eps' L\) for large \(R\). The induction bound is
strictly less than \(ty\), a contradiction.

After \(c\) queries we reach a remaining old set \(A_0\), or the
remaining universe, of size at most \(2L\). Previously its size was
greater than \(2L\), and at most \(2y\) points were removed in the
last step. Put \(B_0\) equal to its complement in the remaining
universe. Then
\begin{equation}\label{eq:stop}
 |A_0|\asymp L,\quad cy\ge a-2L,\quad
 |B_0|,\ |F_i\cap B_0|\ge F:=b-cy-2L ,
\end{equation}
where \(F_i\) runs through the other old requirements. The last
inequality follows by considering unions with the set that triggered
the stop. If it was the universe then \(F\le0\).

\subsection*{An inequality with one witness}

Take \(\ell\) further queries and delete \(z\) points of \(B_0\).
Suppose there exists \(x\in A_0\) such that each selected query
contains \(x\) or has all its outside points deleted. With only \(x\)
marked in \(A_0\), the \(\ell\) answers are fixed. If \(F-z>0\),
the residual minimum for a single mark is at least \(F-z\).
Consequently \(F-z\le(k-c-\ell+1)L\), also true when \(F-z\le0\).
Equivalently,
\begin{equation}\label{eq:witness}
 \begin{aligned}
 W:=\ell L-z
 &\le(k-c+1)L-b+cy+2L\\
 &=kL-\Phi_t-c(L-ty)-(t-1)(cy-a)+3L.
 \end{aligned}
\end{equation}
Taking the empty selection, using \(kL-\Phi_t=O(L\ln P)\) and
\(c(L-ty)=O(L\ln P)\), gives
\[
            cy=a+O(L\ln P),\qquad b-cy=(k-c)L+O(L\ln P).
\]
For the second estimate subtract \(cy\) from
\(b=kL-(t-1)a+O(L\ln P)\). Both \(c\) and \(k-c\) are bounded below
by a positive multiple of \(P\), by the two increment hypotheses.
In particular \(F\asymp PL\), ruling out the universe as trigger.
Every selection satisfying~\eqref{eq:witness} has \(W=O(L\ln P)\)
as an upper bound.

\subsection*{A tree in the remainder of the batch}

Start with \(A'=A_0\), \(B'=B_0\). At any node require that \(A'\)
be hit. All chosen answers are fixed under this restriction. A positive
one contains \(A'\) and a negative one avoids \(A'\cup B'\).
Stop as soon as \(F-z\le5L\), with \(z=|B_0\setminus B'|\).
Until then one may consider the history obtained by marking every
point of \(A'\cup B'\). Apply Lemma~\ref{lem:dichotomy} at \(t-1\)
to this state, keeping \(A'\) as distinguished set and discarding
redundant selected answers. The other old requirements have more than
\(5L\) points in \(B'\), so only unprocessed queries can occur in
the conclusion. Fix any choices of eligible indices at each node.

\paragraph{Single step.}
In case (ii), select the one disjoint query and remove its points
from \(B'\). Leave \(A'\) unchanged. The increase in \(W\) is at least
\(h\lgth|A'|+\gamma|A'|-O(h)\). Empty queries may first be removed
by this rule, as \(|A'|\le2L\).

\paragraph{Split.}
In case (i), select the \(j\ge2\) indicated queries. Denote their
current traces on \(B'\) by \(D_1,\ldots,D_j\). For
\(T\subsetneq[j]\) let \(\pi_T\) be the fraction of \(A'\) lying
in precisely the queries with index in \(T\). The full pattern is
absent. For every proper pattern define
\begin{equation}\label{eq:delta}
 z_T=\left|\bigcup_{i\notin T}D_i\right|,\qquad
 \delta_T=1+C_*j/R-z_T/L\ge0,
\end{equation}
with \(C_*\) from (i) at \(t-1\). For each \(\pi_T>0\) make one
child, retaining that class of \(A'\) and deleting just the union
in~\eqref{eq:delta} from \(B'\). The queries in \(T\) already
contain the new distinguished set. This is the advantage of requiring
only one witness in~\eqref{eq:witness}. For this step put
\begin{equation}\label{eq:split}
 \lambda_T=-\lgth\pi_T,\qquad
 \sigma_T=j-1+\delta_T-\lambda_T,\qquad
 \frac{\Delta W}{L}=j-1+\delta_T-C_*j/R .
\end{equation}
The symbol \(\Delta W\) denotes the increase in \(W\).

\subsection*{A bound on every path}

Each step consumes at least one new index and the stopping rule
must be reached. On a root-to-leaf path write
\[
 x=\sum\lambda_T=\lgth\frac{|A_0|}{|A_{\rm leaf}|},\qquad
 v=\sum(j-1),\qquad d_*=\sum\delta_T ,
\]
where all three sums run over splits only. At any prefix a retained
point witnesses~\eqref{eq:witness}. Since the total negative error in
\(W\) is \(O(kh)=O(L)\), we have \(W/L\ge v+d_*-O(1)\). Thus
\(v+d_*=O(\ln P)\), and \(0\le x\le\lgth |A_0|=O(\ln P)\)
independently of the choices of children. At the leaf
\[
         \ell L=z+W\ge F-5L-O(L)=(k-c)L-O(L\ln P).
\]
The splits use at most \(2v\) queries. Hence there are
\(k-c+O(\ln P)\) single steps, each with \(|A'|\ge|A_0|3^{-x}\).
Summing their logarithmic and linear costs separately yields some
\(\eta>0\) such that
\begin{equation}\label{eq:sum}
 \frac WL\ge v+d_*+\frac{k-c}{R}\big((t-1)g-x\big)
                         +\eta P3^{-x}-O(1).
\end{equation}
Here \(\lgth |A_0|=(t-1)g+O(1)\). The error from the count of
single steps in the logarithmic term is \(O((\ln P)^2/R)\).

Combine~\eqref{eq:witness}, \eqref{eq:stop} and~\eqref{eq:sum}.
Since \(c(L-ty)/L=c(t-2)g/R-O(1)\), the result is
\begin{equation}\label{eq:path}
 \frac{kL-\Phi_t}{L}\ge
 \left(1+\frac{k(t-2)}R\right)g
 +v-x+d_*+\theta(x-g)+\eta P3^{-x}-O(1),
 \qquad \theta=1-\frac{k-c}R .
\end{equation}
For large \(P\) we have \(\rho\le\theta\le1\) for some
\(\rho>0\), since \(c\) is at least a fixed fraction of \(P\)
and \(k/R\to1\). Uniformly for real \(y'\),
\[
       \theta y'+\eta(P/R)3^{-y'}
           \ge c_1\big(|y'|+3^{-y'}\big)-C_1
\]
with \(c_1>0\). This follows immediately on \(y'\ge0\), and by
exponential growth on \(y'<0\).

Finally choose a child maximizing \(\sigma_T\) at each split.
Comparison with a largest class shows that the maximum is at least
\begin{equation}\label{eq:gap}
                j-1-\lgth(2^j-1)\ge0.
\end{equation}
On this path \(v-x+d_*=\sum\sigma_T\ge0\). Using \(y'=x-g\)
and~\eqref{eq:scale} in~\eqref{eq:path} gives
\(kL-\Phi_t\ge(t-1)H\lgth P-O(H)\). As \(kL\le X\), this proves
the proposition.
\end{proof}

\section{From a state to the first batch}\label{sec:root}

\subsection{Completing the proof of Theorem~\ref{th:main}}

For \(r=2\) the empty state has \(\Phi_2=2n\), so Lemma~\ref{lem:cap}
suffices. For \(r\ge3\), suppose the total cost is bounded as
in~\eqref{eq:near}. This includes any strategy needing to be
considered for the lower bound, by taking \(u=0\) if it improves on
the proposed main terms. Use
\[
             t=r-1,\qquad P=(S-q)/t+3,\qquad X=P^t,\quad H=P^{t-1}.
\]
On the first history of Lemma~\ref{lem:history},
\begin{equation}\label{eq:root}
        \frac{p^r}{q+2}=\frac{rn}{q+2}\le\Phi_t\le X .
\end{equation}
In particular, \(q,P=p+O(\sqrt{p\ln p})\), by the mean inequality
for \(q+2\) and \(t\) copies of \(P\). The same product comparison
gives \(X-\Phi_t=O(H\ln P)\). Since both lower bounds
\(a\ge n/(q+2)\), \(b\ge2n/(q+2)\) have positive coefficients
in \(\Phi_t\), we have \(a\sim X/r,\ b\sim2X/r\). By
Proposition~\ref{prop:loss},
\begin{equation}\label{eq:product}
          p^r\le(q+2)P^{t-1}\big(P-(t-1)\lgth P+O(1)\big).
\end{equation}
The \(r\) factors are positive. Taking their arithmetic mean gives
\(S\ge rp+(r-2)\lgth p-O(1)\). The peak lower bound follows from
\(rK_r(n)\ge M_r(n)\). Together with Proposition~\ref{prop:upper}
this proves Theorem~\ref{th:main}.

\subsection{Keeping track of the slack}

Under~\eqref{eq:near}, write \(D=1+u\) as before. In
\eqref{eq:product} the mean is at most \(p+O(D)\), so
\begin{equation}\label{eq:q}
                    q,P=p+O(\sqrt{pD}).
\end{equation}
We will also use
\begin{equation}\label{eq:almost}
             \Phi_t=X-(t-1)H\lgth P+O(DH)
\end{equation}
on the chosen history. Indeed,
\begin{equation}\label{eq:taylor}
 (q+2)P^t
 \le\left(p+\frac{(t-1)\lgth p+u+2+3t}{r}\right)^r
 \le p^r+(t-1)p^{r-1}\lgth p+O(Dp^{r-1}).
\end{equation}
Replacing \(p^{r-1}\lgth p\) by \((q+2)H\lgth P\) in the second
term costs \(O(p^{r-1})\) by~\eqref{eq:q}. Use~\eqref{eq:root}
and Proposition~\ref{prop:loss} to get~\eqref{eq:almost}.

The order of~\eqref{eq:q} for bounded slack is attainable. In
Proposition~\ref{prop:upper} take all \(b_i=\ceil p+2\), then
increase \(b_r\) and decrease \(b_1\) by \(\floor{\sqrt p}\).
The product is at least \(p^r\) for large \(p\), while the sum
is unchanged. The initial partition has \(p+\sqrt p+O(1)\)
queries. Indeed \(V_r/p^r=1+O(1/p)\) and rounding its block size
changes the count by \(O(1)\).

\begin{proof}[Proof of Theorem~\ref{th:first}]
For any \(J\subseteq[q]\), declare all points of its union unmarked.
Write \(N\) for the remaining size and \(q'=q-|J|\). The strategy
still spends \(q\) queries in the first round, so \(P\) is unchanged.
We claim uniformly in \(J\) that
\begin{equation}\label{eq:uniform}
        \frac{rN}{q'+2}\le X-(t-1)H\lgth P+C H=:rU_*.
\end{equation}
If the left side is at most \(X-tH\lgth P\) this is immediate.
Otherwise use Lemma~\ref{lem:history} on the \(q'\) remaining
queries, reinserting the negative answers at their original
positions to obtain a history of the given strategy. We have
\(a\ge N/(q'+2),\ b\ge2N/(q'+2)\) and
\((t-1)a+b\le X\), whence \(a=X/r+O(H\ln P)\) and
\(b=2X/r+O(H\ln P)\). Proposition~\ref{prop:loss} with
\(\eps=1/(3r)\) proves~\eqref{eq:uniform}.

At \(J=\varnothing\), \eqref{eq:uniform} and~\eqref{eq:taylor}
give \(n\le(q+2)U_*\le n+O(Dw)\), where \(w=n/q\asymp p^{r-1}\).
Thus \(U_*=w+O(Dw/q)\), and for every \(J\),
\[
          n-N\ge n-(q+2-|J|)U_*\ge |J|w-O(Dw).
\]
Give each index \(\floor w\) copies, all adjacent to the points
in that query. Every subcollection of copies has neighborhood
deficit \(O(Dw)\), by applying the last inequality to its support.
Adjoin \(\ceil{C'Dw}\) common dummy neighbors with \(C'\) sufficiently
large. Hall's theorem~\cite{hall} gives a matching of all copies.
Remove the dummies. The unmatched copies and the rounding loss
of less than \(q=O(w)\) give the asserted disjoint sets.
\end{proof}

\section{Ternary structure inside a second batch}\label{sec:shape}

We work on the feasible first history of Lemma~\ref{lem:history},
with the state parameters of Section~\ref{sec:root}. Fix the choices
in the tree construction of Section~\ref{sec:loss}. We use the terms
\emph{pair} for a split with \(j=2\), and \emph{larger split} for one
with \(j\ge3\). At a pair write
\[
 B_\alpha=\sum_{T\in\{00,01,10\}}|\pi_T-1/3|^\alpha,\qquad
 J_*=\left|\frac{|D_1|}L-1\right|
       +\left|\frac{|D_2|}L-1\right|+\frac{|D_1\symd D_2|}{L}.
\]
These are measured \emph{before} choosing the child, on the current
sets \(A',B'\). For a path with \(N_2\) pairs set
\[
 \mathcal E_\alpha=|N_2-\lgth p|+\sum_{\rm larger\ splits}j
                       +\sum_{\rm pairs}(B_\alpha+J_*).
\]
For a prefix \(u'\) write \(v_{u'},x_{u'}\) for the two partial
sums defined in Section~\ref{sec:loss}.

\Needspace{16\baselineskip}
\begin{theorem}\label{th:tree}
Fix \(r\ge3\) and \(C_0>0\). Every correct strategy satisfying
\eqref{eq:near} has a feasible first history on which the second
batch has \(k=p+O(\sqrt{pD})\) queries. Inside this batch there
exists a tree of restrictions as in Section~\ref{sec:loss}, with
\(|A_0|\asymp L\) and \(L\sim p^{r-2}\), having the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a path with \(\mathcal E_1=O(D)\).
\item Choose a point uniformly in \(A_0\) and at each split follow
its class. For constants \(c,C>0\) depending only on \(r,C_0\),
and every \(z\ge0\),
\begin{equation}\label{eq:tail}
 \PP\left\{\mathcal E_2+\max_{u'}|v_{u'}-x_{u'}|
             +3^{g-x}>z\right\}\le C\exp(CD-cz).
\end{equation}
Here \(x\) is the final value and \(g=\lgth R\).
\end{enumerate}
\end{theorem}

In particular, with bounded slack the expected number of pairs
differs from \(\lgth p\) by \(O(1)\), and the expected number
violating any fixed positive tolerance on the frequencies or traces
is bounded. The probability is on points of one specified set.
There is no probability model for inputs to the search problem.

\begin{proof}
The construction and estimates through~\eqref{eq:path} apply under
\eqref{eq:almost}. The preliminary assumption
\(\Phi_t\ge X-tH\lgth P\) in the proof of Proposition~\ref{prop:loss}
was used only to obtain \(X-\Phi_t=O(H\ln P)\), which holds here
as well. On every path we obtain
\begin{equation}\label{eq:budget}
 \frac{X-kL}{L} + v-x+d_* + c_1\big(|x-g|+3^{g-x}\big)\le C_2D.
\end{equation}
Indeed \((X-\Phi_t)/L=(t-1)g+O(D)\) and
\((k/R-1)g=o(1)\). On the maximizing path of~\eqref{eq:gap},
\(v-x+d_*\ge0\), so \(X-kL=O(DH)\). Apply the mean inequality
to \(k+3\) and \(t-1\) copies of \(R\), and use~\eqref{eq:q}.
This proves the claims on \(k\) and \(L\).

\paragraph{A selected path.}
On that path \(|x-g|+\sum\sigma_T=O(D)\). For \(j\ge3\) the
right side of~\eqref{eq:gap} is at least \(c_2j\) for a fixed
\(c_2>0\), by strict inequality for each \(j\) and the limit
\(1-\lgth 2>0\) after division by \(j\).
At a pair let \(\sigma\) denote the maximal score. For each pattern,
\[
                    \pi_T\le 3^{\sigma-\delta_T}/3.
\]
If \(\sigma\) is sufficiently small, the three probabilities are
all at most \(1/3+O(\sigma)\), hence all at least \(1/3-O(\sigma)>0\).
Inserting these lower bounds shows that every \(\delta_T=O(\sigma)\).
The same bound with a larger constant holds for larger \(\sigma\),
since \(0\le\delta_T\le1+2C_*/R\). Thus \(B_1+\sum_T\delta_T=O(\sigma)\).
For any pair, the three \(z_T\) in~\eqref{eq:delta} are the union
size and the two individual trace sizes. The identity
\(|D_1\symd D_2|=2|D_1\cup D_2|-|D_1|-|D_2|\) gives
\begin{equation}\label{eq:trace}
                 J_*\le C_3\left(\sum_T\delta_T+1/R\right).
\end{equation}
The total \(1/R\) error is \(O((\ln P)/R)\) since \(v=O(\ln P)\).
At larger splits the selected \(\delta_T\) is \(O(j)\). Hence
\(d_*=O(D)\), \(|v-x|=O(D)\), and
\(0\le v-N_2\le\sum_{j\ge3}j=O(D)\).
This proves (a).

\paragraph{A random path.}
At each split define its local cost
\[
        Z=\begin{cases}
           B_2+\sum_T\delta_T,& j=2,\\
           j,& j\ge3 .
           \end{cases}
\]
For some absolute \(c_3>0\) and all large \(P\), we have
\begin{equation}\label{eq:hell}
          \sum_{\pi_T>0}\sqrt{\pi_T\,3^{-(j-1)}}\,3^{-\delta_T/2}
                 \le \exp(-c_3Z).
\end{equation}
For \(j\ge3\) the sum is at most
\(\sqrt{(2^j-1)/3^{j-1}}\) by Cauchy--Schwarz and we use the gap
above. For a pair,
\[
  1-\sum_T\sqrt{\pi_T/3}
      =\frac12\sum_T(\sqrt{\pi_T}-\sqrt{1/3})^2
      \ge B_2/8 .
\]
If every \(\pi_T\ge1/6\), multiplying the summands by
\(3^{-\delta_T/2}\) increases the deficit by at least a fixed
multiple of \(\sum_T\delta_T\), since \(0\le\delta_T\le2\).
Otherwise the deficit is already bounded below by a positive
constant and \(Z\) is bounded. This proves~\eqref{eq:hell} in
all cases, including absent patterns.

Each leaf has probability \(3^{-x}\). Multiplying~\eqref{eq:hell}
along the tree, or inducting from the leaves, gives
\[
 \E\left[3^{-(v-x+d_*)/2}\exp\left(c_3\sum Z\right)\right]\le1.
\]
Single steps have just one child and contribute a factor of one.
By~\eqref{eq:budget}, for some \(c_4,C_4>0\) this implies
\begin{equation}\label{eq:mgf}
        \E\exp\left(c_4\left(\sum Z+|x-g|+3^{g-x}\right)\right)
                                  \le\exp(C_4D).
\end{equation}

It remains to control the path length relative to the shrinkage.
Every prefix can be extended by taking a largest class at each
subsequent split, so \(v-x\) never decreases on that extension.
Dropping the nonnegative terms in~\eqref{eq:budget} at its end gives
\(v_{u'}-x_{u'}\le C_2D\) at every prefix. In the other direction,
take the first prefixes with \(v_{u'}-x_{u'}\le-z\). Their
subtrees are disjoint, and
\[
          \sum_{u'}3^{-x_{u'}}\le3^{-z}\sum_{u'}3^{-v_{u'}}
                               \le3^{-z}.
\]
The last inequality holds because the weights \(3^{-v_{u'}}\)
of the children sum to at most the weight of the parent.
Now \(0\le v-N_2\le\sum Z\), \(|g-\lgth p|=o(1)\),
and~\eqref{eq:trace} controls the trace terms.
Markov's inequality applied to~\eqref{eq:mgf}, together with the
prefix bound, proves~\eqref{eq:tail}.
\end{proof}

\begin{corollary}\label{cor:cores}
Along the path in Theorem~\ref{th:tree}(a), the intersections
\(D_1\cap D_2\) at the pairs are disjoint subsets of \(B_0\).
Their total size is \(L\lgth p+O(DL)\). At each pair the two current
traces can be made equal to the corresponding intersection by
deleting \(O(DL)\) incidences in total over the path.
\end{corollary}
\begin{proof}
At least one of the two indices is absent from the retained type.
Its trace is deleted, so the intersection is unavailable at later
steps. The aggregate estimates follow by summing \(J_*\).
\end{proof}

For a near-optimal peak bound the same history has even less freedom
in the batch sizes. Suppose each batch has size at most
\(B=p+(r-2)\lgth p/r+u\), with the same range of \(u\). Use the
first history in the proof above with total budget \(rB\).
If \(S'\) is \(q\) plus the largest cost of a continuation after this
history, the proof from~\eqref{eq:root} to~\eqref{eq:product} applies
with \(S'\) in place of \(S\). It uses only this particular history
and the bounds on \(a,b\). Hence \(S'\ge rp+(r-2)\lgth p-O(1)\).
On a maximizing continuation every batch has size \(B-O(D)\),
since the sum of all deficits from \(B\) is \(O(D)\).

\begin{corollary}[Location of the pairs]\label{cor:location}
Along the selected path of Theorem~\ref{th:tree}(a), the number of
single steps taken with at most \(i\) pairs already processed is at
most \(C D\,3^{i+CD}\) for every integer \(i\ge0\). In particular
for bounded slack, after \(h_0\ge1\) single steps at least
\(\lgth h_0-O(1)\) pairs have occurred.
\end{corollary}
\begin{proof}
Retain half the linear contribution of the single steps in
\eqref{eq:sum} in its original form, halving \(\eta\).
The argument giving~\eqref{eq:budget} then bounds
\(\sum_{\rm single}|A'|/L\) by \(O(D)\) on the selected path,
since \(\sum\sigma_T\ge0\). Before a single step, if \(i'\) pairs
have been processed, the corresponding prefix satisfies
\[
     x_{u'}=v_{u'}+\sum_{u'}\delta_T-\sum_{u'}\sigma_T
                          \le i'+O(D),
\]
by the bounds on \(d_*\) and the larger splits. Thus each step with
\(i'\le i\) contributes at least a constant times \(3^{-i-CD}\)
to the sum. This proves both assertions.
\end{proof}
The order of processing here is part of the restriction argument.
The tests themselves are all simultaneous.

\section{Further questions}

The lower bound identifies a particular history and nested restrictions
of a batch. It leaves open how the extracted pairs for different
histories constrain one another. Even in a single batch the tree
can choose different queries on different branches. It would be
useful to determine when one can find a common list of pairs.
A second question concerns a fixed request for \(d\ge3\) elements.
A separate manuscript in preparation treats three rounds. For
\(r\ge4\) and \(d\ge3\), how does the logarithmic correction depend
on both parameters? The obstruction to a common point used
in~\eqref{eq:gap} is then replaced by a condition on small transversals.

\Needspace{30\baselineskip}
\section*{Formalization and contributions}
\paragraph{Lean supplement.}
The source archive includes proofs in Lean 4.37.1 with Mathlib
v4.37.1. The file \nolinkurl{anc/Audit.lean} gives checking instructions
and prints the definitions and theorem statements. The query model
and its two costs are compared with binary decision trees in
\nolinkurl{ReaderAudit.same_game}. The underlying search library
\nolinkurl{RoundSearch} is reproduced unchanged from~\cite{first}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{th:main}, real asymptotics & \texttt{SearchLib.two\_mark\_second\_term}\\
Simultaneous upper bounds & \texttt{Applications.simultaneous}\\
Integer construction & \texttt{Second.Upper.simultaneous}\\
Theorem~\ref{th:first}, first batch & \texttt{SearchLib.Hall.theorem2}\\
Theorem~\ref{th:tree}, paths and tails & \texttt{SearchLib.Paths.theorem3}\\
Theorem~\ref{th:tree}, \(L/p^{r-2}\to1\) & \texttt{SearchLib.Scale.theorem3\_uniform}\\
\bottomrule
\end{tabular}
\end{center}
For Theorem~\ref{th:tree} the formal parameter \(t\) is \(r-2\).
The witness includes a second batch, a tree on a labelled subsequence
of its queries, and a path for each point. Probabilities and expectations
are finite averages over the initial set. The formal proofs use
integer thresholds internally. They verify existence and the stated
estimates without identifying every choice in the paper's construction
with a particular choice in the code.

\paragraph{Contributions and use of AI.}
The author selected the research direction and scope and has checked
and understood the problem, the main conclusions and some examples.
OpenAI Codex carried out most of the research, developed the construction
and proofs, searched the literature, ran finite checks, wrote and tested
the Lean formalization, and drafted and revised the manuscript.
The author's review of the proofs and Lean code is incomplete.

\paragraph{License.}
This paper and its Lean supplement are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}